\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Power Sets over Graphs of Histories}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Full Power Sets and Definable Tests over Graphs of Histories},
  pdfkeywords={Cumulative hierarchy, infinitary logic, simulation, power sets, fixed points}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{L_{\omega_1,\omega_1}}
\newcommand{\F}{\mathfrak F}
\newcommand{\N}{\mathfrak N}
\newcommand{\cc}{\mathfrak c}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Full Power Sets and Definable Tests\\over Graphs of Histories}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A single binary relation can record both graph successors and the
members of sets built over the graph. We characterize the full
cumulative hierarchies of nonzero limit height $\theta\le\delta$
over graphs realizing each coherent history of finite observations
once. The test requires a unique witness for each maximal compatible
family of requests. Simulation at depth $\delta$ bounds the region
for positive membership requests. Comparing finite walk lengths
alone selects height $\omega$.

The quantifier over families ranges over arbitrary subsets of a
region. For $|\theta|\le\cc=2^{\aleph_0}$ we construct an
$\LL$-elementary substructure of size $\cc$ preserving the whole graph
and all ranks. Every countable or definable subset of a region is
coded, yet $2^\cc$ subsets are missing at each finite power set step.
Even definable fixed point tests with external well-founded
dependencies succeed. For any nonzero limit $\theta$, an $\LL$-elementary substructure
retaining the graph and every rank cut can omit a subset of the graph
exactly when $|\theta|^{\aleph_0}<2^\cc$. This criterion holds in
the original language and in each fixed expansion by at most $\cc$
finitary symbols.
\end{abstract}



\section{Introduction}

A directed edge can record a transition between states or the
membership of an object in a collection. Suppose that a single
relation records both, without marking which vertices play which
role. Can a condition on simultaneous answers to requests recover the
two roles and determine how many collections exist?

We study this question with two types of request. One specifies the
finite observations to be made at a vertex of the graph. The other
asks that a given object belong, or fail to belong, to a collection.
A family can be checked for pairwise compatibility before one knows
whether it has a simultaneous witness. Positive membership requests
must be confined to a common region. Allowing every vertex at once
would lead to the Russell diagonal. To specify a region we compare
the lengths of walks from existing vertices, stopping at graph points.

A simple example illustrates the distinction between the two roles.
If a graph vertex has the single successor $d$ and a collection
has the single member $d$, their rows in the relation coincide.
Once every finite graph row and every bounded collection are present
and each part is extensional, such coincidences identify precisely
the graph vertices. Proposition~\ref{prop:roles} gives the exact
condition on the graph for recovery in a full hierarchy. The challenge is to formulate the test before
any of these properties is known.

Theorems~\ref{thm:bare} and~\ref{thm:height} start with the
successor closure of entries in duplicate rows. They derive
well-founded membership and show that the closure step becomes
redundant. Comparison of finite walks gives all finite ranks.
With simulation to depth $\delta$, the possible heights are exactly
the nonzero limits at most $\delta$. Fixing the height leaves
considerable freedom in the actual graph rows
(Corollary~\ref{cor:many}).

How much of this conclusion survives if a family must be defined
inside the structure? Theorem~\ref{thm:gap} preserves the graph,
the exact height and all ranks of retained objects while losing
subsets even at the first step. Every definable maximal family still has a unique witness.
Theorem~\ref{prop:threshold} gives the exact cardinal bound
for omitting a subset at a specified finite power set step while
keeping all rank cuts. The converse uses only the original relation.
In particular, the obstruction is present even when no auxiliary
functions are named. Theorem~\ref{thm:guard} treats a further
test in which graph and membership answers may depend on one
another. Its proof transfers the existence of an obstruction to
well-founded dependence without naming an order.

\paragraph{Relation to earlier work.}
The history space is the completion of the hereditarily finite
sets described by Abramsky \cite[Props.~5.1 and 6.2]{Abramsky}.
Levy's analysis of the final chain of the countable powerset
functor gives the corresponding projections and successor relation
at $\omega$ \cite[Props.~4.7, 5.2 and 5.4, Lemma~5.3]{Levy}.
We allow actual rows that are proper dense subsets of the closed
rows. Freedom in the choice of transitions with prescribed
finite projections occurs also in the construction of
quasi-canonical models \cite[Section~2 and Example~3.1]{Schroeder}.
The classification of cumulative hierarchies up to height
and the extension of bijections on atoms are classical
\cite{Zermelo,Button,BW}. In particular, Button
\cite[Section~6 and Appendix~A]{Button} treats the extension to
atoms with a designated predicate. Here the graph is recovered
from the same relation as membership, and the region test that
permits collection also bounds the height.

Elementary submodels of iterated power sets already occur in
the study of simple type theory \cite[Section~1]{Tzouvaras}.
For a related two-sorted construction with a fixed lower domain
and a definability constraint on the upper domain, see Linnebo
and Roberts \cite[Lemma~3]{Linnebo}. We require that bounded
definable subsets have codes. We do not require every coded set
to be definable from lower-level parameters.
We use the standard infinitary downward L\"owenheim--Skolem
construction. The points to check here are preservation of the
intrinsic regions, even for uncountable comparison depths, and the
effect of externally witnessed dependencies. We work in ZFC.
All families and orders are sets in the ambient universe unless
a definability restriction is explicit.

\section{Observations and requests}\label{sec:tests}

\subsection{The graph of histories}

Write $\PP$ for the power set. Let
$T_0=\{\ast\}$ and $T_{h+1}=\PP(T_h)$ for $h<\omega$.
Let $q_1:T_1\to T_0$ be the unique map and let
$q_{h+2}:T_{h+2}\to T_{h+1}$ be direct image under $q_{h+1}$.
Each map is surjective. The space of histories is
\[
 Z=\{z\in\textstyle\prod_{h<\omega} T_h:
                 q_{h+1}(z_{h+1})=z_h\text{ for all }h\}.
\]
Each finite type extends to a history. The factors are finite discrete
spaces, and the coherence equations make $Z$ compact. For a graph
with vertex set $D$ and successor rows $R(d)\subseteq D$, put
\[
 \tau_0(d)=\ast,\qquad
 \tau_{h+1}(d)=\{\tau_h(e):e\in R(d)\}.
\]
The sequence at each $d$ is coherent by induction. Call the graph
\emph{separated} if the map $d\mapsto(\tau_h(d))_h$ is injective,
and a \emph{full implementation} if this map is bijective onto $Z$.

\begin{lemma}\label{lem:hist}
Full implementations exist. Every such graph has cardinality
$\mathfrak c=2^{\aleph_0}$, and each finite subset of its vertices
occurs as an actual successor row.
\end{lemma}
\begin{proof}
Write $\pi_h$ for projection on $T_h$. The closed subset
\[
             K(z)=\{y\in Z:y_h\in z_{h+1}\text{ for all }h\}
\]
has $\pi_h[K(z)]=z_{h+1}$, since coherence lets any specified member
lift successively. Conversely each closed $A\subseteq Z$ is $K(z)$
for the history defined by $z_{h+1}=\pi_h[A]$. Indeed a closed set
is determined by its projections, since the coordinate cylinders
form a base. The equalities $q_{h+1}\pi_{h+1}=\pi_h$ ensure
coherence of the prescribed history, with $z_0=\ast$. For $R(z)=K(z)$ the projection identity gives
$\tau_h(z)=\pi_h(z)$ by induction, so this is a full implementation.
Identifying
any full implementation with $Z$, its row at $z$ has closure $K(z)$
by equality of projections. When $K(z)$ is finite the actual row
must equal it.

For the cardinality, let $p_j$ be the history of the initial vertex
of a directed chain of length $j$ ending in a terminal vertex.
These histories are distinct and converge to the history $p_\infty$
of a single loop. For every $A\subseteq\omega$ the set
$\{p_\infty\}\cup\{p_j:j\in A\}$ is closed and determines a different
history. The reverse bound follows from the countable product.
\end{proof}

\subsection{Two roles in one relation}

Start with a set $U$ and a relation $E$ on it, writing
$E(v)=\{w:E(v,w)\}$. First compute $C$ and its closure $D$ under successors.
\begin{align}
 C&=\{u:\exists b\ne c\ (E(b)=E(c)\ \land\ u\in E(b))\},
                                                  \label{eq:duplicate}\\
 D&=\{v:\text{a finite }E\text{-path leads from some }u\in C
                       \text{ to }v\},\qquad X=U\setminus D .
                                                  \label{eq:roles}
\end{align}
Paths of length zero are included. Thus $D$ is successor closed.
On $D$ put $R(d)=E(d)$ and regard its points as atoms for collection.
For membership put $S(x)=E(x)$ when $x\in X$ and
$S(d)=\varnothing$ when $d\in D$. In particular a membership path
stops at an atom even if it has many graph successors. We call the
elements of $X$ codes. Neither separation on $D$ nor extensionality
on $X$ is assumed.

For $a\in U$ let $L(a)$ be the set of lengths of finite walks from
$a$ following $S$. Walks may repeat vertices. Set
\begin{equation}\label{eq:region}
 B_a^\omega=\{v:L(v)\subseteq L(a)\},\qquad
 \mathcal B_\omega=\{\varnothing\}\cup\{B_a^\omega:a\in U\}.
\end{equation}
A region $B$ will always be fixed for a whole family of requests.

\subsection{Maximality before realization}

An input is a pair $(d,x)\in D\times X$. The following requests are
available for a region $B$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A graph request $(h,A)$ asks for $\tau_{h+1}(d)=A$,
where $A\subseteq T_h$. Begin with $\varnothing$ or any actual
answer $\tau_{h+1}(e)$ for $e\in D$. One may adjoin at most one type
$\tau_h(e')$ of a vertex $e'\in D$. The resulting sets, including
the starting sets, are exactly the available answers.
\item A membership request $(v,b)$ with $v\in U$ and $b\in\{0,1\}$
asks for $\mathbf1_{v\in S(x)}=b$. Value $1$ is available exactly at
$v\in B$. Value $0$ is always available.
\end{enumerate}
The two kinds are tagged separately. Graph requests are compatible
when their projections to the smaller of the two specified levels
agree. Membership requests are compatible unless they prescribe
opposite values at the same position. Requests of different kinds
are always compatible.

Write $\mathsf M(\mathcal B)$ for the condition that, for every
$B\in\mathcal B$, every inclusion-maximal pairwise compatible family
of available requests has exactly one simultaneous witness in
$D\times X$. Maximality merely says that no further compatible
request can be added. By taking unions of chains, any compatible
family extends to a maximal one. Families need not be definable.
In particular, for each fixed $B$, prescribing a bit at every
position amounts to choosing an arbitrary subset of $B$. The
test uses this full external quantifier from the outset.

\begin{lemma}[Separation of the two requirements]\label{lem:split}
For any system $\mathcal B$ of regions containing $\varnothing$,
$\mathsf M(\mathcal B)$ holds exactly when the graph is a full
implementation and, for every $B\in\mathcal B$, the map
\[
     \{x\in X:S(x)\subseteq B\}\longrightarrow\PP(B),
                 \qquad x\longmapsto S(x)
\]
is a bijection.
\end{lemma}
\begin{proof}
Assume $\mathsf M(\mathcal B)$. A maximal family for the empty region
forces both sorts to be nonempty. Every single available request
is realizable, since it extends to a maximal family. At depth $h$
the empty answer is therefore realized. From a realized answer
one may request one further old type. Iterating this finite argument
produces all subsets of the actual $h$-types. Induction from
$T_0$ now realizes all formal types at every finite level. Hence all
graph requests are available.

For each $z\in Z$ take the requests $(h,z_{h+1})$ at every depth
and prescribe zero at every membership position. This is a maximal
family for the empty region. Every history therefore occurs and
there is an empty code. Replacing either component of a witness by
another with identical answers shows that histories and the empty
code are unique. For any $A\subseteq B$ with $B\in\mathcal B$,
use the same graph requests and prescribe all bits of $A$ on $U$.
This maximal family supplies a unique code with row $A$.

Conversely, under the two bijectivity assumptions, every graph
request is available. A compatible set of such requests extends to
a history by projection from arbitrarily high specified levels, by
extending a deepest request, or by using any history if none is
specified. In a maximal family the extension shows that every
depth is specified. Every membership position is specified as well,
since an absent bit could be set to zero. These data give a history
and a subset of $B$, so there is exactly one witness.
\end{proof}

The two requirements interact through the recovery of the roles
and the definition of the regions. For an arbitrary region system
the lemma says nothing about uniqueness of codes whose rows do
not fit in a region.

\section{The exact height of collection}\label{sec:classification}

Over a set of atoms $D$ use a fixed injective coding
$A\mapsto\widehat A$ with values disjoint from $D$. Equivalently,
use formal symbols for the atoms and tagged sets for the codes. Define
\[
 V^D_{<0}=\varnothing,\qquad
 V^D_{<\alpha+1}=D\sqcup\{\widehat A:A\subseteq V^D_{<\alpha}\},
 \qquad
 V^D_{<\lambda}=\bigcup_{\alpha<\lambda} V^D_{<\alpha}
\]
at nonzero limits $\lambda$. The rows of codes are $S(\widehat A)=A$.
In particular the empty code and the atoms enter at the same stage.
For example, $V^D_{<1}=D\sqcup\{\widehat\varnothing\}$ and
$V^D_{<2}$ already contains codes for $D$ and for
$D\cup\{\widehat\varnothing\}$. Only the former code represents
a subset of the atoms.
A graph on $D$ yields a single relation on a nonzero limit stage
by retaining its graph rows on $D$ and using membership rows
elsewhere.

\begin{theorem}\label{thm:bare}
A relation $E$ satisfies $\mathsf M(\mathcal B_\omega)$ with
\eqref{eq:duplicate}--\eqref{eq:region} if and only if it is
isomorphic to the relation on $V^D_{<\omega}$ obtained from a full
implementation on $D$ as above. In every such relation $D=C$.
Both roles and each fixed finite power set sort over $D$, with its
incidence, are first-order definable without parameters. Every
isomorphism of the graph parts extends uniquely to the whole
relations, and every isomorphism arises in this way.
\end{theorem}

To explain why finite walks give exactly this height, we use
the following standard approximations to simulation, with one
transition label \cite[Definition~30]{Simulation}.
\begin{align*}
 Q_0&=U^2,\\
 (v,w)\in Q_{\alpha+1}
 &\ \Longleftrightarrow\
 (\forall y\in S(v))(\exists z\in S(w))\ (y,z)\in Q_\alpha,\\
 Q_\lambda&=\bigcap_{\alpha<\lambda}Q_\alpha
                  \qquad(\lambda\text{ a nonzero limit}).
\end{align*}
Use $B_a^\delta=\{v:(v,a)\in Q_\delta\}$ and
$\mathcal B_\delta=\{\varnothing\}\cup\{B_a^\delta:a\in U\}$.
For finite $n$, membership in $Q_n$ means inclusion of lengths
through $n$. Indeed a longest walk up to that bound in the first
argument must be matched in the second, by successive uses of
the defining clause. Conversely, suppose the longest length up to
$n+1$ on the left is $k>0$ and the right admits a walk of length
$k$. The first step of this one walk gives a successor matching
every left successor through depth $n$, by induction, since every
left continuation has length at most $k-1$ up to that depth.
For $k=0$ there is nothing to match.
This gives exactly \eqref{eq:region} at $\omega$. For the related
longest-path characterization of simulation on finite unlabelled
graphs, see Ganardi, G\"oller and Lohrey \cite[p.~21]{Ganardi}.
For infinite graphs a vertex can have arbitrarily long finite walks
without an infinite one, so the distinction between $Q_\omega$ and
later stages matters.

\begin{theorem}\label{thm:height}
For every ordinal $\delta$, the models of $\mathsf M(\mathcal B_\delta)$
are precisely the relations over a full implementation on $D$
constructed on $V^D_{<\theta}$ for a nonzero limit ordinal
$\theta\le\delta$, up to isomorphism.
\end{theorem}

\begin{proof}
Assume $\mathsf M(\mathcal B_\delta)$. By Lemma~\ref{lem:split}
we have a full implementation and a unique code for every subset
of each region. In particular, no region can be $U$. Such a
region would give a code $r$ for $\{x\in X:x\notin S(x)\}$,
contradicting the bit at $r$.

We claim that membership is well-founded. If $a_{i+1}\in S(a_i)$ for
$i<\omega$, then $U\times\{a_i:i<\omega\}\subseteq Q_\alpha$
for every $\alpha$, by transfinite induction. Thus
$B_{a_0}^\delta=U$, which we just excluded.
Choice now gives well-foundedness. Put
$\rho(v)=\sup_{y\in S(v)}(\rho(y)+1)$ with empty supremum zero.

Forster's membership game \cite[Definition~2.2]{Forster} uses the
same one-sided matching rule and identifies the winning relation
on well-founded sets with rank comparison. See also Jech
\cite[Corollary~25.7]{Jech} for order-preserving maps between trees.
Here we need the exact comparison at each depth. For every well-founded $S$,
transfinite induction gives
\begin{equation}\label{eq:truncate}
 (v,w)\in Q_\alpha
 \quad\Longleftrightarrow\quad
        \min\{\rho(v),\alpha\}\le\min\{\rho(w),\alpha\}.
\end{equation}
At zero this is immediate. At a successor, if
$\rho(w)\ge\alpha+1$, some child of $w$ has rank at least
$\alpha$, which can match every child of $v$ by induction.
If $\rho(w)<\alpha+1$, each child of $w$ has rank less than
$\alpha$, so matching a child of $v$ requires a child of $w$
of at least its actual rank. This holds for all children exactly
when $\rho(v)\le\rho(w)$. Indeed, for any $\beta<\rho(w)$ the
supremum defining $\rho(w)$ yields a child of rank at least
$\beta$, even if there is no child of largest rank. At a limit, a violation of the
inequality is already seen at $\rho(w)+1$ below the limit.

Consequently no vertex can have rank at least $\delta$, since
its region would be $U$. Hence $B_a^\delta$ consists exactly of
the vertices of rank at most $\rho(a)$. In particular every code
row lies in a region, giving extensionality of all codes by the
uniqueness above. Each $a$ has a singleton code of strictly higher
rank. Therefore $\theta=\sup_{a\in U}(\rho(a)+1)$ is a nonzero
limit ordinal at most $\delta$. Every rank below $\theta$ occurs.
For $\beta<\theta$, the least realized rank at least $\beta$
cannot exceed $\beta$, since a larger one would have a child of
rank at least $\beta$. This last argument applies to any well-founded
membership relation.

Fix the atoms and send each code recursively to the tagged set of
the images of its members. This preserves rank and is injective by
extensionality and induction on rank. Conversely, for a tagged set
of rank $\alpha<\theta$ assume by induction that all its members
have preimages. Choose an old $a$ of rank at least $\alpha$.
The preimages belong to $B_a^\delta$, so their set has a code.
This proves surjectivity onto $V^D_{<\theta}$.

Conversely, construct the indicated relation on $V^D_{<\theta}$.
No two distinct graph points have the same row, by separation,
and no two distinct codes do, by extensionality. A duplicate row
therefore comes from a graph point and a code, with all its entries
in $D$. For every $d\in D$ there is a graph point with actual row
$\{d\}$ by Lemma~\ref{lem:hist}, and the singleton code has the
same row. Thus $C$ of \eqref{eq:duplicate} is exactly the given
graph part, which is already successor closed. The intrinsic
reading recovers both original roles.

Formula \eqref{eq:truncate} applies, so every subset of
$B_a^\delta$ is represented at rank at most $\rho(a)+1<\theta$.
The same holds for the empty region, using the empty code.
Lemma~\ref{lem:split} completes the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bare}]
The only nonzero limit at most $\omega$ is $\omega$. Moreover
$C=D$ by the recovery argument, so even the reachability in
\eqref{eq:roles} can be omitted in the resulting models.
Starting from $A_0=D$, put
\begin{equation}\label{eq:next}
 A_{n+1}=\{x\in X:S(x)\subseteq A_n\}.
\end{equation}
Members of $A_n$ have rank at most $n$. Each $A_n$ lies in a
region because all finite ranks occur. Thus $x\mapsto S(x)$
identifies $A_{n+1}$ with $\PP(A_n)$, and $A_n$ itself has a
code. For each fixed $n$ the recursion can be unfolded into a
first-order formula using \eqref{eq:duplicate}. Incidence is
the restriction of $E$ from the code to its members. Finally
every isomorphism preserves $C$. A graph isomorphism extends
uniquely by sending each code to the code of the images of
its members, by induction on finite rank. The same recursion works
at any common height in Theorem~\ref{thm:height}. Distinct power set
sorts may overlap as subsets of $U$ (the empty code belongs to every
positive sort). One can take separate copies when reading them as
a many-sorted structure.
\end{proof}

\begin{corollary}
No fixed finite comparison depth has a model. The first depth
admitting a model in which the entire finite-rank hierarchy
is a single coded row is $\omega+\omega$.
\end{corollary}
\begin{proof}
Such a row has rank $\omega$. The least limit height strictly
above $\omega$ is $\omega+\omega$, and at this height the
tag of $V^D_{<\omega}$ is present.
\end{proof}

\begin{corollary}\label{cor:many}
At each admissible height there are exactly $2^{\cc}$ isomorphism
types, even if every graph row is required to be at most countable.
Each individual model has only the identity automorphism.
\end{corollary}
\begin{proof}
Identify the graph vertices with $Z$ by their histories. Every graph
isomorphism preserves all finite types, hence must be the identity
in this presentation. The graph determines the rest at fixed height,
and there are at most $2^{\cc}$ relations on $Z$. For the reverse
bound, for each infinite $A\subseteq\omega$ let $z_A$ have
$K(z_A)=\{p_\infty\}\cup\{p_j:j\in A\}$ as in Lemma~\ref{lem:hist}.
Independently for every such $A$ retain or remove $p_\infty$
in this row. Both choices have the same closure. For every other
row take a countable dense subset of $K(z)$, possible since $Z$
is second countable. The projections are unchanged, so an induction
on depth preserves every history. The $\cc$ independent choices
give $2^\cc$ pairwise nonisomorphic models.
\end{proof}

\begin{proposition}\label{prop:roles}
Take any directed graph on $D$ and combine it with the full
hierarchy of nonzero limit height $\theta$ as above. The following
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every vertex has an incoming graph edge.
\item The original vertex set $D$ is parameter-free first-order
definable in the combined relation.
\item Every automorphism of that relation preserves $D$ setwise.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $D_*=\bigcup_{d\in D}R(d)$. Each graph row also occurs as a
code row, and two distinct codes never have equal rows. Hence
$C=D_*$. This proves \textup{(i)} implies \textup{(ii)}, which
implies \textup{(iii)}.

If $d\in D\setminus D_*$, put $e=\widehat{R(d)}$. Interchange
$d$ and $e$, fix all other graph vertices, and on the remaining
codes put $\pi(\widehat A)=\widehat{\pi[A]}$ recursively in the
original membership rank. The image rank is at most the original
rank plus one, by induction, so all images exist at the given
limit height. The map fixes $D_*$ pointwise and sends no outside
point into it. Hence $\pi[A]=R(d)\subseteq D_*$ implies
$A=R(d)$, and no remaining code maps to $e$. Induction on rank
now gives $\pi^2=\mathrm{id}$, since applying the code rule twice
to a remaining code acts twice on each member. The graph rows
and the row of $e$ are subsets of $D_*$, and $d,e$ have identical
rows. Thus $\pi$ is an automorphism moving a vertex to a code,
contradicting \textup{(iii)}.
\end{proof}

\section{Checking two inputs at a time}\label{sec:pair}

Fix a region $B$. A reply map on $D\times X$ returns either a
request or the silent symbol $\bot$. A finite procedure has
a finite menu of compatible available requests and branches
on finitely many finite-depth graph answers and membership bits.
It may stay silent, and it may return a request from its menu
only when the input fails it. A map passes the \emph{two-input test}
if on each sample of at most two inputs its replies can be reproduced
by a single finite procedure, allowed to depend on that sample.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:pair}
The two-input test is equivalent to the conjunction of the
following three conditions. Every nonsilent reply is an available
request failed by its input, all such replies are pairwise compatible,
and the reply is constant on inputs with the same history and the
same membership row. It is also equivalent to reproducibility on
every finite sample. The third condition is automatic under graph
separation and code extensionality.
\end{lemma}
\begin{proof}
Testing one input gives legality, and testing two gives
compatibility. A finite procedure cannot distinguish inputs
agreeing on all answers, which gives the third condition.
Conversely, keep one input from each class of identical answers
in a finite sample. Use its nonsilent replies as the menu. For each pair of distinct representatives,
choose a graph answer or membership bit separating them.
These finitely many tests distinguish the representatives.
The third condition then gives the prescribed reply on each
represented class.
Branch on the resulting strings, recheck the prescribed failure
before replying, and remain silent on all other answer patterns.
\end{proof}

The implication from two inputs to all finite samples is also an
instance of the majority case of Baker--Pixley interpolation
\cite[Theorem~2.1]{Baker}. Indeed, combine three finite procedures
by returning a reply occurring at least twice, with $\bot$ in case
of a three-way tie. Keep requests occurring in at least two menus.
Any two retained requests share an original menu, so this is again
a finite procedure. For a sample of size at least three, inductively obtain procedures
for the three subsamples formed by omitting, in turn, one of three
distinct points. At every point at least two procedures agree with
the target. This proves the interpolation implication directly,
without a finiteness assumption on the universe of replies.

\begin{proposition}\label{prop:pair}
Every compatible family of available requests for every
$B\in\mathcal B_\delta$ has a witness if and only if, for each
such $B$, every reply map passing the two-input test is silent
somewhere. If the graph is separated and the codes extensional,
these conditions are both equivalent to $\mathsf M(\mathcal B_\delta)$.
\end{proposition}
\begin{proof}
The nonsilent replies of a map passing the test form a compatible
family. Any witness to that family cannot receive a failed request
from the map. Conversely, suppose some compatible family has
no witness. Well-order the family externally and report the first
failed request at each input. This map is constant on identical answer patterns, passes the test by
Lemma~\ref{lem:pair} and has no silent input, even vacuously if
the input domain is empty. Hence every compatible family has
a witness. As in Lemma~\ref{lem:split}, the realization of
single requests gives all graph requests. Every maximal family
then specifies every depth and bit. Separation and extensionality
give uniqueness.
\end{proof}

\begin{example}\label{ex:local}
Both the sample size and the common region matter. Work in
a full model of height $\omega$ with $\mathcal B_\omega$.
Fix a nonempty $B$ and $v\in B$. At each input return the
membership request at $v$ opposite to the actual answer. Every
one-point sample is reproducible, but the map is silent nowhere.
The empty and singleton codes expose incompatible replies.

Now allow a different region on each finite sample and return
$(x,1)$ at $(d,x)$. This request fails since $x\notin S(x)$.
Every finite set of codes has bounded rank, so each sample is
reproducible with its own region. The range uses all of $X$ as
positive positions, which have unbounded finite rank. Hence
there is no common region and the map is silent nowhere.
\end{example}

\section{An elementary substructure missing subsets at every step}
\label{sec:gap}

Fix any full implementation on $D$ and any nonzero limit $\theta$.
Let $\F$ be the relation on $V^D_{<\theta}$. We allow any fixed
expansion of $\F$ by at most $\cc$ finitary symbols. Here and in Section~\ref{sec:guards}, \emph{definable} means definable in that language by
$\LL$, with countable conjunctions, disjunctions, blocks of
quantifiers and parameter tuples. Quantifiers range over the
structure in question, including codes of arbitrary available rank.
An expansion is chosen before the substructure is constructed.

There are only countably many graph requests. A definable family
is specified by two formulas in a vertex variable for the two
membership bits and a sentence for each graph request deciding
its inclusion. Each formula or sentence may use parameters.
A definable reply map uses the input as additional variables and
also specifies when the reply is $\bot$. The total parameter set
in either description is countable.

In the full structure put
\begin{equation}\label{eq:cut}
   t_\beta=\widehat{V^D_{<\beta}}\qquad(\beta<\theta).
\end{equation}
Indeed $V^D_{<\beta}$ consists of exactly the objects of rank
less than $\beta$, by induction on the defining stages. The code
$t_\beta$ exists and has rank $\beta$, since its members include
$t_\xi$ for every $\xi<\beta$ and all have rank below $\beta$.
In particular $t_0$ is the empty code.

\begin{theorem}\label{thm:gap}
If $|\theta|\le\cc$, there exists $\N\preccurlyeq_{\LL}\F$
of size $\cc$ containing $D$ and all $t_\beta$ for $\beta<\theta$.
It preserves the entire graph and the rank of every retained object.
The following hold simultaneously for all $\delta\ge\theta$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $\N$ the duplicate rows recover $D$, the codes are
extensional and the membership relation is well-founded of height
$\theta$. Each intrinsic region is the trace of the corresponding
region in $\F$. It has a code, as does every countable or definable
subset of it.
\item Every definable maximal compatible family of available
requests has exactly one witness. Every definable reply map passing
the two-input test is silent somewhere. The latter conclusion also
holds for arbitrary such maps of countable range.
\item Each nonempty region and each $A_n$ in $\N$ has size $\cc$
and has $2^\cc$ subsets without codes. For every $n<\omega$,
\[
       \{S(x):x\in A_{n+1}\}\subsetneq\PP(A_n),
\]
although the left side contains all countable and all definable
subsets of $A_n$.
\end{enumerate}
The restriction $|\theta|\le\cc$ is necessary for any well-founded
membership relation of this height on a set of size $\cc$.
\end{theorem}

\begin{proof}
\emph{The elementary substructure.}
We spell out the usual cardinal bound for infinitary elementary
substructures (compare \cite[Section~2]{Boney} and the chain
construction in \cite[Corollary~2.6]{Soukup}). Include constants
for all graph points and all the codes in \eqref{eq:cut}. There are at most
$\mathfrak c$ formulas up to renaming bound variables, since
each syntax tree is countable and
$\mathfrak c^{\aleph_0}=\mathfrak c$. Start with $D$ and the
interpretations of the constants. Build an increasing chain of
length $\omega_1$ inside the full expansion. At each successor
stage add function values on old tuples and, for each true
existential formula over the old parameters, including a countable
existential block, choose one tuple
of witnesses in the full structure. Use unions at limits.
Each stage has cardinality at most $\mathfrak c$ and so does
the union. Every countable tuple in the union appears together
at some stage by regularity of $\omega_1$. Induction on formulas,
using the chosen tuples at the existential step, proves
elementarity. The union has size exactly $\mathfrak c$ by
Lemma~\ref{lem:hist}.

\emph{Ranks and regions.}
All rows in the smaller structure are taken relative to its
domain $N$. Since \eqref{eq:duplicate} is first-order and all
of $D$ is retained, it again picks out exactly $D$. In fact
every $\LL$-elementary substructure contains $D$ automatically.
Each graph point is the unique vertex satisfying the duplicate-row
formula and the countable conjunction specifying its finite types.
Each fixed finite type is first-order expressible by recursion on depth. This set
is successor closed and all its rows are unchanged. Distinct
retained codes have a distinguishing retained member by
elementarity. Thus $S_{\N}(v)=S_{\F}(v)\cap N$ on $N$, and
well-foundedness is inherited.

Restriction gives $\rho_{\N}(v)\le\rho_{\F}(v)$. Prove equality
by induction on $\gamma=\rho_{\F}(v)$. For each $\beta<\gamma$,
the full structure satisfies
\[
  \exists y\ \bigl(y\in S(v)\ \land\ \neg E(t_\beta,y)\bigr).
\]
A witness in $\N$ has old rank at least $\beta$ and below
$\gamma$, so has that same rank in $\N$ by induction. Thus
$\rho_{\N}(v)>\beta$ for every $\beta<\gamma$. This argument
applies elementarity separately for each $\beta$, even at ranks
of uncountable cofinality. The retained $t_\beta$ realize all
ranks below $\theta$. Conversely, the no-gap argument in
Theorem~\ref{thm:height} shows that any such height requires at
least $|\theta|$ vertices.

For $a\in N$ of rank $\gamma$ and all $\delta\ge\theta$,
\eqref{eq:truncate} gives
\begin{equation}\label{eq:trace}
 B^{\delta,\N}_a
  = S_{\N}(t_{\gamma+1}) = B^{\delta,\F}_a\cap N .
\end{equation}
Here $\gamma+1<\theta$, since $\theta$ is a limit. Use $t_0$ for
the empty region. Consequently all subsequent formulas can use
one parameter $t_\xi$ for the chosen region. They need no formula
for the possibly uncountable approximation $Q_\delta$.

Every countable subset $\{a_i:i\in I\}$ of this smaller region
has a code, since
\[
       \exists x\in X\ \forall v\
       \left(E(x,v)\longleftrightarrow\bigvee_{i\in I} v=a_i\right)
\]
holds in $\F$ and transfers to $\N$. For the empty set the
disjunction is false. For a definable subset use
$E(t_\xi,v)\land\varphi(v)$ in place of the disjunction. In
$\F$ the formula with the same parameters may define a larger
set, still bounded by $S_{\F}(t_\xi)$. Its code exists by
Theorem~\ref{thm:height}, so the existential statement transfers.
A countable subset unbounded in rank is not covered by this argument.

\emph{Definable tests.}
To check maximality of a defined family,
one checks compatibility and asks whether any single absent
available request could be added. Quantification over membership
requests uses vertices and two bit values. For graph requests
use countable conjunctions over the finite lists at all depths.
The assertions of compatibility, maximality and existence of
exactly one witness are therefore all expressible in the same
logic. Reinterpret the defining formulas with the same parameters in
$\F$. The family can acquire new membership requests there.
Maximality transfers because the test for a single addable request
quantifies over the entire current domain. Thus the reinterpreted
family is maximal in $\F$, where Theorem~\ref{thm:height} gives
a unique witness. This last statement transfers back.

For a definable reply map, totality and functionality transfer,
as do legality and compatibility in Lemma~\ref{lem:pair}.
The third condition is automatic in both structures. The existence
of a silent input follows by Proposition~\ref{prop:pair} in the
full structure and elementarity. For an arbitrary map of countable
range, realize its compatible graph requests in the unchanged
graph and take a code for its countably many positively requested
positions in the common region. This input satisfies all requests
ever returned and must receive $\bot$.

\emph{Missing subsets.}
Each nonempty region contains $D$. Singletons give injections
$A_n\to A_{n+1}$ in $\N$, starting from $A_0=D$. All these sets
therefore have size $\cc$. Each $A_n$ lies in the region coded by
$t_{n+1}$, so the preceding countability and definability arguments
apply. A code for a subset of $A_n$ belongs to $A_{n+1}$ by
\eqref{eq:next}. On each of the sets in question there are
$2^\cc$ subsets and at most $\cc$ codes, leaving $2^\cc$ omissions.
\end{proof}

\begin{corollary}\label{cor:gap}
For each $\delta\ge\omega$ the condition $\mathsf M(\mathcal B_\delta)$
cannot be characterized by any set of $\LL$ sentences in the
single relation. This remains true with any full graph fixed
pointwise and named, and with the height fixed at any admissible
$\theta$ with $|\theta|\le\cc$, even naming every $t_\beta$.
\end{corollary}
\begin{proof}
The structures in Theorem~\ref{thm:gap} agree on all such sentences.
In $\N$ fix an omitted subset of $D$. Request its full bit pattern
on the entire domain and one complete graph history, using the
region of any atom. This maximal compatible family has no witness.
Its first-failure map passes every finite sample but cannot be
definable or have countable range. For the unrestricted conclusion
one may take $\theta=\omega$.
\end{proof}

\subsection*{The exact bound with the rank cuts retained}

A familiar closure result for elementary submodels of $H(\chi)$
(the sets of hereditary size less than a regular cardinal $\chi$)
says that a set in a submodel is included in it if its size is
bounded by a cardinal that belongs to the submodel together with
all its predecessors \cite[Theorem~1.6]{Dow}. Two features of our
setting require care. The height itself need not be represented,
and the size bound below involves countable sequences of ordinals
that can be unbounded in height.

The size bound on $\theta$ in Theorem~\ref{thm:gap} concerns
substructures of size $\cc$. If their size is unrestricted we can
locate the first power set step at which an omission is possible.
Write $\mu_0=\cc$ and $\mu_{n+1}=2^{\mu_n}$, so
$|A_n^{\F}|=\mu_n$. Retaining the rank cuts will mean that each
individual $t_\beta$ belongs to the substructure. This does not
presuppose that the sequence of cuts is itself coded.

\Needspace{14\baselineskip}
\begin{theorem}\label{prop:threshold}
Fix any nonzero limit height $\theta$, any expansion as above
(including the original language), and $n<\omega$. Put
$\kappa=|\theta|^{\aleph_0}$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa<\mu_{n+1}$.
\item Some $\N\preccurlyeq_{\LL}\F$ contains $D$, every $t_\beta$
for $\beta<\theta$ and the full sorts $A_i^{\F}$ for $i\le n$,
but leaves some subset of $A_n^{\F}$ without a code.
\end{enumerate}
In this case one can omit $\mu_{n+1}$ subsets at that step while
preserving ranks, regions and the definable tests of
Theorem~\ref{thm:gap}\textup{(i)--(ii)}. If \textup{(i)} fails,
every such elementary substructure containing all rank cuts
contains all of $A_{n+1}^{\F}$, even in the single-relation language.
\end{theorem}

\begin{proof}
\emph{Construction.}
Apply the elementary construction of Theorem~\ref{thm:gap} starting
also with every element of the first $n+1$ sorts. The starting
set and the language have size at most $\lambda=\max\{\kappa,\mu_n\}$.
Since $\mu_n$ is a power of two with infinite exponent,
$\mu_n^{\aleph_0}=\mu_n$, and $\kappa^{\aleph_0}=\kappa$.
Thus $\lambda^{\aleph_0}=\lambda$ and the construction has size
at most $\lambda$. Under \textup{(i)} this is less than
$\mu_{n+1}$. The argument using retained cuts still proves rank
and region preservation. There are at most $\lambda$ codes for the
$\mu_{n+1}$ subsets under consideration.

\emph{A closure fact in the original language.}
Let $\N\preccurlyeq_{\LL}\F$ contain all the cuts. We claim that
for each code $b\in N$,
\begin{equation}\label{eq:smallrow}
       W=S_{\F}(b),\qquad |W|\le\kappa
       \quad\Longrightarrow\quad W\subseteq N .
\end{equation}
For countable $W$, transfer the assertion that a countable list
exhausts the row, and apply elementarity with that list of
parameters back in $\F$. The empty row is immediate. For larger
$W$, we distinguish its members by countable sequences of values
in a single bounded set, using only coded relations.

For coding, put
$\langle a,b\rangle=\widehat{\{\widehat{\{a\}},\widehat{\{a,b\}}\}}$.
The pair is first-order definable and injective in its two
arguments. Its rank is at most the larger argument rank plus two.
Thus any binary relation on objects of ranks at most $\gamma$
has a code of rank at most $\gamma+3$ in $\F$ whenever
$\gamma<\theta$. This uses the limit hypothesis. Graphs of functions
are coded in the same way.

Let $\nu$ be the least cardinal with $\nu^{\aleph_0}\ge |W|$.
Then $\nu\le|\theta|$ and $\nu\le |W|$. Here $\nu$ may be
finite, since even two values can distinguish continuum many
objects by countable sequences. In $\F$ require a
subset $M\subseteq W$ with a well-order $<$ and a sequence
of functions $f_j:W\to M$ for $j<\omega$ satisfying
\begin{equation}\label{eq:separate}
      \forall x,y\in W\quad
     \Bigl[\Bigl(\bigwedge_{j<\omega} f_j(x)=f_j(y)\Bigr)
                       \ \Longrightarrow\ x=y\Bigr].
\end{equation}
Require also that no proper initial segment of $M$ admits such
a sequence of functions from $W$. This is an $\LL$ assertion
with parameter $b$. Quantify over codes for $M$, the order and
the function graphs, using a countable block for the last ones.
For each $m\in M$ negate the same existence assertion with
codomain $M_{<m}$. Well-ordering is expressed by linearity and
the absence of a countable descending sequence.

In $\F$ these requirements have their full external meaning,
since $W$ is rank bounded and all the indicated relations have
codes. A well-order of type $\nu$ on a subset of $W$ and an
injection $W\to\nu^\omega$ supply witnesses. Choose witnesses
in $\N$ by elementarity. With these same countably many parameters
the requirements hold back in $\F$. From now on read the witnesses
in $\F$. Their order type must be exactly $\nu$. A smaller order
type contradicts minimality of $\nu$, and a larger one has a
proper initial segment of type $\nu$ that admits the required
sequence.

\emph{Recovering the elements of $M$.}
For $\beta<\nu$, the element at position $\beta$ in $M$ is
uniquely specified by the order, $M$ and the retained $t_\beta$.
Here is a formula that avoids any assumption that the entire
order type has a code. Ask for a function $r$ on $M_{\le m}$
with values in $X$, satisfying $r(m)=t_\beta$ and
\begin{equation}\label{eq:recover}
  S(r(u))=\bigcup_{v<u}
       \bigl(D\cup\{x\in X:S(x)\subseteq S(r(v))\}\bigr)
              \quad (u\le m).
\end{equation}
This is first-order with the function given by its graph code.
Induction along the well-order forces $r(u)=t_\xi$ at position
$\xi$, since the union of $V^D_{<\zeta+1}$ for $\zeta<\xi$
is $V^D_{<\xi}$, including the empty union. At position $\beta$
the required function really has a code. Its graph uses arguments
in $W$ and values of rank at most $\beta<\theta$, so the code has rank
at most $\max\{\rho(b),\beta\}+3<\theta$ even if $\nu=\theta$. Distinct cuts have
distinct ranks. By uniqueness and elementarity this $m$ belongs
to $N$. Consequently $M\subseteq N$.

For each $x\in W$ all values $f_j(x)$ are now in $N$.
By \eqref{eq:separate}, $x$ is the unique member of $W$ with this
countable list of values. Elementarity with those values and the
function codes as parameters yields $x\in N$, proving
\eqref{eq:smallrow}.

Finally $A_{n+1}^{\F}$ has a unique code in $\F$ definable
without parameters by \eqref{eq:next}. This code belongs to $N$.
If $\mu_{n+1}\le\kappa$, \eqref{eq:smallrow} thus forces the
entire sort into $N$. The same holds for the lower sorts, so
all these rows retain their full membership. This proves the
converse without using any symbol of the expansion.
\end{proof}

In particular, $n=0$ gives the threshold $|\theta|^{\aleph_0}<2^\cc$
for omitting a subset of $D$. The negative direction uses all
rank cuts individually. It makes no assertion about elementary
substructures allowed to discard some of them.

\section{Simultaneous fixed points with external dependencies}
\label{sec:guards}

Elementarity directly transfers the assertion that a specified
internal rule is legal. An order justifying the rule need not have been supplied as a
parameter. We prove that an external witness to well-founded
dependence in the substructure still suffices.

An input $(d,x)$ has a binary answer vector with coordinates in
the disjoint union $I=G\sqcup U$, where
\[
 G=\{(h,t):h<\omega,\ t\in T_h\}.
\]
At $(h,t)$ the answer is $1$ if $t\in\tau_{h+1}(d)$, and at
$v\in U$ it is $1$ if $v\in S(x)$. A proposal assigns to every
input two sets $P\subseteq D$ and $Q\subseteq U$, which may
vary with the input. Its output bits test $t\in\tau_h[P]$ and
$v\in Q$. Require a common region $B$ with $Q\subseteq B$
at all inputs. In the elementary substructures the region is
computed there. Stationarity means equality of all input and
output bits. In particular the collection row must equal $Q$,
whereas only the finite projections of the graph row are tested.

Call an assignment \emph{guarded} if some well-founded strict
partial order on the coordinates makes each output bit determined
by input bits strictly earlier in the order. This means agreement
on all predecessors implies equality of that output bit for any
two actual inputs. Dependencies may cross between the two parts.
There is no bound on the number of earlier coordinates read.
A definable proposal is given by two formulas specifying membership
in the proposed sets with the input as variables.

For well-founded reference graphs and Boolean networks see
Beringer and Schindler \cite[Corollaries~3.3 and 3.6]{BerSch}
and Beringer \cite[Corollary~2.4.61]{Beringer}.
For $f:M\to\{0,1\}^I$ with $M\subseteq\{0,1\}^I$, write
$\Delta_f(A)$ for the coordinates whose output is determined
by agreement on $A$ among inputs in $M$. This is the total-input
case of Rivello's dependence operator
\cite[Definition~4.1 and Lemma~4.2]{Rivello}.
An obstruction $J$ in \eqref{eq:block} below says exactly that
$A=I\setminus J$ is proper and $\Delta_f(A)\subseteq A$.
By the least fixed point characterization for monotone operators
\cite[Theorem~1]{Tarski}, absence of obstructions says that the
least fixed point of $\Delta_f$ is all of $I$.

The fixed point
part of the next lemma also follows from the strictly contracting
map theorem of Prie\ss-Crampe and Ribenboim \cite[Theorem~2.7]{PCR}.
After well-ordering coordinates compatibly with the guard, measure
distance by the first disagreement, in reverse order with an added
zero. Prescribing an initial segment defines a closed fibre, so
compactness gives spherical completeness. A guard pushes every
first disagreement strictly later unless the two images agree.
For the signal-space version, including the converse with a
totally ordered time set, see Matsikoudis and Lee \cite{MatLee}.
We include the elementary proof to isolate the obstruction
used in the transfer argument.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:block}
For $M\subseteq\{0,1\}^I$ let $f:M\to\{0,1\}^I$ be a map.
A guard exists exactly when there is no nonempty $J\subseteq I$
such that
\begin{equation}\label{eq:block}
 \forall i\in J\ \exists z,z'\in M\quad
 [\,z|_{I\setminus J}=z'|_{I\setminus J}\ \land\ f_i(z)\ne f_i(z')\,].
\end{equation}
If $M$ is nonempty compact, $f[M]\subseteq M$ and a guard exists,
there is exactly one fixed point.
\end{lemma}
\begin{proof}
In a guarding order a minimal element of $J$ would have its
output decided outside $J$, contradicting \eqref{eq:block}.
Conversely start with no marked coordinates. At every successor
stage mark all remaining coordinates whose decisions agree on
any two inputs agreeing on the marked coordinates. Take unions
at limits. This iteration stabilizes because strict increases
cannot persist to the successor cardinal of $|I|$. Any nonempty
unmarked remainder would satisfy \eqref{eq:block}. If there is
none, ordering by entry stages gives a guard.

For the fixed point assertion, well-order the coordinates
compatibly with a guard by ranking them and well-ordering each
rank. Maintain a nonempty closed fibre of inputs with specified
initial answers whose image remains in that fibre. Initially
use $M$. The next output bit is constant on the current fibre.
Impose that value on the corresponding input bit. The new fibre
contains the image of the preceding one, so remains nonempty and
invariant. At limits take intersections by compactness. The last
fibre is an invariant singleton. Two fixed points could not differ
at a first coordinate, proving uniqueness.
\end{proof}

\begin{theorem}\label{thm:guard}
In any full model of Theorem~\ref{thm:height}, every guarded
proposal with a common region has exactly one stationary input.
In the elementary substructures constructed in
Theorems~\ref{thm:gap} and~\ref{prop:threshold}, for
$\delta\ge\theta$ the same holds for
every definable proposal of this kind, even when the witnessing
guard is entirely external.
\end{theorem}
\begin{proof}
In the full model restrict to inputs with $S(x)\subseteq B$.
Their vectors form a compact space. Indeed the graph coordinates
are a copy of $Z$, with each finite type written by its bits.
The membership coordinates form the full cube on $B$, with
zeroes elsewhere, and the two parts vary independently. Every
proposed graph set has coherent finite projections, and the
proposed membership set stays in $B$. Thus the proposal gives
a guarded self-map of this compact space. Apply
Lemma~\ref{lem:block}. The answer vectors identify inputs by
separation and extensionality. Any stationary input lies in the
restriction because its membership row equals its output.

Now start with a definable proposal on $\mathfrak N$ and interpret
the defining formulas in $\mathfrak F$. The common bound transfers,
using $t_{\gamma+1}$ from \eqref{eq:trace} for a nonempty
region or $t_0$ for the empty region. Suppose no guard
exists there on the full domain of inputs. Take an obstructing
$J$ from Lemma~\ref{lem:block}. Its membership coordinates must
lie in $B$, since the remaining membership outputs are constantly
zero. Hence $J\cap U$ is represented by a code in $\mathfrak F$.
Its graph part $J\cap G$ is a fixed subset of a countable set.

With this graph part held fixed, existence of such an obstruction
is a statement of $L_{\omega_1,\omega_1}$. Quantify over a code
$b$ for the membership part, requiring $S(b)\subseteq B$.
This existential quantifier does not assume that the particular
code in $\F$ belongs to $\N$. Agreement off that part is expressed by
quantifying over vertices outside the coded row, and agreement
off the graph part uses a countable conjunction. For each graph
coordinate in the part use one conjunct asking for a pair of
inputs as in \eqref{eq:block}. For the membership coordinates
quantify over members of the code. Include nonemptiness of the
combined obstruction. All output bits are given by the original
formulas, since a proposed graph bit asks for some member of
$P$ of the specified finite type. This sentence with parameters
would transfer to $\mathfrak N$, producing an actual obstruction
to the assumed external guard. Therefore the full proposal has
a guard, possibly a different one.

The first part now gives a stationary input in the full model.
Stationarity itself is expressible by countably many graph tests
and a universal membership test. Its existence and uniqueness
transfer to the smaller model.
\end{proof}

\Needspace{14\baselineskip}
\begin{corollary}\label{cor:budget}
Assume that the recovered graph is separated and the codes are
extensional. For any $\delta$, the full condition
$\mathsf M(\mathcal B_\delta)$ is equivalent to existence of a
stationary input for every guarded proposal satisfying the following
additional restrictions, still with one common region.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On graph coordinates the guard orders strictly by depth,
leaving coordinates of equal depth incomparable.
\item At each input the combined output row, with its two parts
tagged separately, adds at most one member to the input row or to
some finite row of an existing pair. Precisely, for input $(d,x)$
write $W(d,x)=R(d)\sqcup S(x)$. We require
\[
       |(P\sqcup Q)\setminus W(e,y)|\le 1
\]
for $(e,y)=(d,x)$ or for some pair $(e,y)$ with $W(e,y)$ finite.
Arbitrary deletions are allowed.
\end{enumerate}
\end{corollary}

\begin{proof}
Theorem~\ref{thm:guard} gives necessity. Conversely, the empty
proposal forces nonempty sorts, a terminal vertex and an empty code.
A stationary graph answer for a finite target set gives that exact
row. Indeed any point outside the finite set is distinguishable from
all its members at a single finite level by separation, and the
individual members are likewise distinguishable from each other.
Constant finite proposals with empty collection part therefore
generate all finite graph rows one addition at a time, borrowing the
previous finite row paired with the empty code. Induction realizes
all finite types.

If $z\in Z$ were missing, choose for each $n\ge1$ a finite actual
row whose projection at level $n-1$ equals $z_n$. At an input with
first disagreement with $z$ at level $n$, propose this finite graph
row and the empty collection row. To decide its output at depth
$h$, it suffices to know the input through level $h$. If the first
disagreement has not occurred by then, the output at that depth is
$z_{h+1}$ by projection. The input through level $h$ uses just
the graph bits of depths strictly below $h$. The proposed finite
row can always be borrowed together with the empty code. Thus the guard is valid and the first
disagreement prevents stationarity.

For $A\subseteq B\in\mathcal B_\delta$, well-order $A$ by $\prec$
and put
\[
 P(d,x)=\varnothing,\qquad
 Q(d,x)=\{v\in A:\{u\in A:u\prec v\}\subseteq S(x)\}.
\]
Only the first missing member can be added. This is guarded by the
given order on $A$, with all other outputs constant. At a stationary
input transfinite induction gives every member of $A$, and all
outside bits vanish. Thus every subset of each region has a code.
Together with full histories, separation and extensionality, this
realizes maximal families uniquely as in Theorem~\ref{thm:height}.
\end{proof}

For an omitted subset of $D$ in Theorem~\ref{thm:gap}, the last
construction gives a guarded proposal satisfying both restrictions
and lacking a stationary input. By Theorem~\ref{thm:guard} it
cannot be definable. Also, if the region could vary with the input,
the construction with $A=U$ would defeat stationarity even in a
full model. Each individual output then lies in the input row
together with at most one extra vertex, hence in some region, but
a stationary row would have to contain its own code.

\begin{example}\label{ex:zero}
The allowance of one addition in Corollary~\ref{cor:budget} is
sharp. Take $D=\{p_j:j<\omega\}\cup\{p_\infty\}$ with
$R(p_0)=\varnothing$, $R(p_{j+1})=\{p_j\}$ and
$R(p_\infty)=\{p_\infty\}$. Adjoin the empty code and close under
singleton codes, with no further codes. Duplicate singleton rows
recover exactly $D$. The graph is separated and codes are extensional.

With zero additions, every permitted output has at most one entry
in each part, and both rows are realized. Input vectors form a
compact space. The graph factor is the convergent sequence with
its limit from Lemma~\ref{lem:hist}, and the membership factor is
the closed set of binary vectors with at most one nonzero bit.
Thus every such guarded proposal has a unique stationary input
by Lemma~\ref{lem:block}. Yet the graph lacks all two-element
rows, so the full condition fails at every comparison depth.
\end{example}

\begin{proposition}\label{prop:coded}
For a definable guarded proposal in the elementary substructures
of Theorem~\ref{thm:guard}, a guard on $G\sqcup B$ can be represented
by a code, with all coordinates outside $G\sqcup B$ placed first.
This need not reproduce the specified external order.
\end{proposition}
\begin{proof}
Work first in $\F$ with the reinterpreted proposal and its
guard from the proof of Theorem~\ref{thm:guard}. Write
$C'=G\sqcup B$. Keep the guard on $C'$ and put $I\setminus C'$
as a first incomparable block. The outputs on this block are
constant, and each remaining coordinate has retained all of its
earlier dependencies.

Represent graph indices by distinct markers $m_g\in D$, $g\in G$,
and use two further atoms as tags for the graph and membership
parts. Use the ordered pair
$\langle a,b\rangle=\widehat{\{\widehat{\{a\}},\widehat{\{a,b\}}\}}$
to tag the markers and the elements of $B$, and again to form
pairs of tagged coordinates. If elements of $B$ have rank at
most $\gamma$ (use zero when $B$ is empty), tagged coordinates
have rank at most $\gamma+2$, their pairs at most $\gamma+4$
and a code for the relation at most $\gamma+5<\theta$ in $\F$.

The existence of such a code can be expressed in $\LL$. The
coordinate domain is defined by the two tags, the region parameter
and a countable disjunction for the markers. Require that the coded
pairs give a strict partial order and exclude a descending sequence
by negating a countable existential block with the consecutive
comparison tests. For each coordinate require equal output on any
two inputs agreeing off $C'$ and on its coded predecessors. These
bit tests use the same countable graph cases and quantified
membership cases as in Theorem~\ref{thm:guard}. Pair formation
is first-order and total in both structures by elementarity.

Transfer the existence assertion to $\N$. The resulting order
is genuinely well-founded, as countable quantifier blocks range
over all external sequences of elements of $N$. Adding the
initial block yields the required guard.
\end{proof}

\section*{AI use declaration}
OpenAI's ChatGPT assisted in developing and checking mathematical
arguments, comparing the literature, and drafting and revising the text.

\end{document}